\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\one}{\mathbf 1}

\title{Stanley's averaging procedure on $\{1,\dots,n\}$:\\ the least and the most numbers of moves}
\author{Vamshi Jandhyala}
\date{30 November 2026\\[2pt]\small Preprint v1, doi:10.5281/zenodo.24698885; \texttt{github.com/jvvk/mathematics}, tag
\texttt{stanley-averaging-moves-v1}}

\begin{document}
\maketitle

\begin{abstract}
A move on a finite multiset of integers replaces two distinct elements $a\ne b$ of the same parity by two copies of
$(a+b)/2$; the procedure stops when no move is possible. Stanley asked for the least and the most numbers of moves to
termination from $\{1,\dots,n\}$. We prove that the most is $(n^3-n)/24$ for odd $n$ and $(n^3-4n)/24$ for even $n$,
and the least is $(n-1)/2$ for odd $n$ and $2\fl{n/4}$ for even $n$. The upper bound comes from the variance, which
drops by at least $2$ at each move; it is attained because a move between $x-1$ and $x+1$ is a chip-firing move run
backwards, so a maximal sequence is the reversal of the stabilisation of a single pile of chips (two adjacent piles when
$n$ is even). The lower bound counts distinct values, with a parity argument when $4\mid n$. Stanley's second question,
which player wins the two-player version for odd $n$, remains open; we record computed values for $n\le 15$.
\end{abstract}

\section{The question}

The following procedure is a variant of one suggested by Patrek Ragnarsson, then aged ten, and was posed by Richard
Stanley on MathOverflow \cite{MO}. Let $M$ be a finite multiset of integers. A \emph{move} chooses two elements $a\ne b$
of $M$ of the same parity and replaces them by two copies of $\tfrac12(a+b)$. The procedure \emph{terminates} when no
move is possible, that is, when $M$ has at most one distinct value of each parity. It must terminate, since the sum of
squares drops at every move. Stanley asked for the least and the most numbers of moves to termination, in particular
from $M=\{1,2,\dots,n\}$; write $L(n)$ and $U(n)$ for these.

\begin{example}\label{ex:five}
Take $n=5$. Averaging $1$ with $5$ and then $2$ with $4$ gives $\{3,3,3,3,3\}$ after two moves; this is Hopkins's
observation \cite{MO} that $\{1,\dots,2m+1\}$ terminates in $m$ moves. At the other extreme,
\[
\{1,2,3,4,5\}\xrightarrow{(2,4)}\{1,3,3,3,5\}\xrightarrow{(3,5)}\{1,3,3,4,4\}\xrightarrow{(1,3)}\{2,2,3,4,4\}
\xrightarrow{(2,4)}\{2,3,3,3,4\}\xrightarrow{(2,4)}\{3,3,3,3,3\}
\]
takes five moves, and no sequence takes more. Each move here averages two numbers at distance exactly $2$.
\end{example}

YCor computed the full set of stopping times for $n\le 8$ in the comments to \cite{MO}, and random runs for $n=9$ that
reached $30$ moves; Ryba \cite{MO} showed by a symmetry strategy that the second player wins the two-player game on
$\{1,\dots,2m\}$. Stanley also noted the general upper bound $\tfrac12\sum(a_i-k)^2$, with $k$ the integer nearest the
mean. The values of $L$ and $U$ for general $n$ were not known.

\begin{theorem}\label{thm:main}
For every $n\ge1$,
\[
U(n)=\begin{cases}\dfrac{n^3-n}{24}, & n\text{ odd},\\[6pt] \dfrac{n^3-4n}{24}, & n\text{ even},\end{cases}
\qquad
L(n)=\begin{cases}\dfrac{n-1}{2}, & n\text{ odd},\\[6pt] 2\fl{n/4}, & n\text{ even}.\end{cases}
\]
\end{theorem}

The first values, for $n=1,\dots,13$, are $U=0,0,1,2,5,8,14,20,30,40,55,70,91$ and $L=0,0,1,2,2,2,3,4,4,4,5,6,6$.
They agree with YCor's lists for $n\le8$ and with exhaustive search for $n\le 16$ (Section~\ref{sec:verify}).
For odd $n$ the maximum equals Stanley's bound; for even $n$ his bound is $(n^3+2n)/24$ and the maximum is smaller by
$n/4$, because the final state cannot be constant. The sequence $U(n)$ is OEIS A006918 shifted by two places \cite{OEIS}.

The key observation for the maximum is that averaging $x-1$ and $x+1$ to $x,x$ is the reverse of a chip-firing move
at $x$, in which a site holding at least two chips sends one to each neighbour. A long averaging sequence is then a
chip-firing stabilisation read backwards, and the stabilisation of a single pile of $n$ chips is the classical
``disks, balls and walls'' game of Anderson, Lov\'asz, Shor, Spencer, Tardos and Winograd \cite{ALSSTW} (see also Klivans's book \cite{Klivans}). Propp \cite{Propp} described the same reversed move, bringing chips at $k-1$ and $k+1$
together at $k$, as ``reverse chip-firing'', and noted that unlike chip-firing it is not confluent; the new point here
is that this game is Stanley's procedure restricted to $|a-b|=2$, and that the variance bound makes the reversed
stabilisation extremal for every $n$.
Figure~\ref{fig:odometer} shows the picture for $n=7$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.9cm,y=0.42cm]
  \begin{scope}
    \draw[gray] (0.3,0) -- (7.7,0);
    \foreach \x in {1,...,7} \node[below, font=\small] at (\x,0) {$\x$};
    \foreach \k in {1,...,7} \fill[blue!60] (4,\k-0.5) circle (0.32);
    \node[font=\small] at (4,-2.2) {$\tau=7\,\delta_4$};
  \end{scope}
  \draw[->, thick] (8.2,3.5) -- (9.6,3.5) node[midway, above, font=\small] {fire};
  \draw[<-, thick] (8.2,2.5) -- (9.6,2.5) node[midway, below, font=\small] {average};
  \begin{scope}[xshift=9.4cm]
    \draw[gray] (0.3,0) -- (7.7,0);
    \foreach \x in {1,...,7} {\node[below, font=\small] at (\x,0) {$\x$}; \fill[blue!60] (\x,0.5) circle (0.32);}
    \foreach \x/\v in {1/0,2/1,3/3,4/6,5/3,6/1,7/0} {
      \fill[orange!35] (\x-0.3,1.4) rectangle (\x+0.3,1.4+\v);
      \node[font=\scriptsize, above] at (\x,1.4+\v) {$\v$};}
    \node[font=\small] at (4,-2.2) {$\one_{[1,7]}$, with the odometer $v$ above};
  \end{scope}
\end{tikzpicture}
\caption{Seven chips at site $4$ stabilise to one chip at each of $1,\dots,7$. The bars show how often each site fires;
their total $1+3+6+3+1=14=U(7)$ is the length of the reversed sequence of averaging moves from $\{1,\dots,7\}$.}
\label{fig:odometer}
\end{figure}

\section{The upper bound}

Let $\mu=(n+1)/2$, the mean of $\{1,\dots,n\}$. A move preserves the sum and the number of elements, so the mean stays
$\mu$. Put $\Phi(M)=\sum_{x\in M}(x-\mu)^2$, counting multiplicity.

\begin{lemma}\label{lem:phi}
A move on $a,b$ lowers $\Phi$ by $(a-b)^2/2$, which is at least $2$, with equality if and only if $|a-b|=2$.
\end{lemma}

\begin{proof}
With $c=(a+b)/2$, the change is $2(c-\mu)^2-(a-\mu)^2-(b-\mu)^2=-(a-b)^2/2$. As $a\ne b$ have the same parity,
$|a-b|\ge2$.
\end{proof}

\begin{proposition}\label{prop:upper}
Every sequence of moves from $\{1,\dots,n\}$ has at most $(n^3-n)/24$ moves for odd $n$ and at most $(n^3-4n)/24$ for
even $n$.
\end{proposition}

\begin{proof}
Initially $\Phi=\sum_{x=1}^n(x-\mu)^2=(n^3-n)/12$. By Lemma~\ref{lem:phi} each move costs at least $2$, and
$\Phi\ge0$ always. For even $n$ the mean $\mu$ is a half-integer, so every term $(x-\mu)^2$ is at least $1/4$ and
$\Phi\ge n/4$. Hence the number of moves is at most $\Phi_0/2=(n^3-n)/24$, respectively $(\Phi_0-n/4)/2=(n^3-4n)/24$.
\end{proof}

A sequence attains this bound exactly when every move has $|a-b|=2$ and the final state has $\Phi=0$ (odd $n$, all
elements equal to $\mu$) or $\Phi=n/4$ (even $n=2m$, every element equal to $m$ or $m+1$; equal sums force $m$ copies
of each).

\section{Attaining the upper bound: reverse chip-firing}

A \emph{configuration} is a finitely supported $\sigma:\mathbb Z\to\mathbb Z_{\ge0}$, read as $\sigma(x)$ chips at site
$x$. A site with $\sigma(x)\ge2$ may \emph{fire}: it loses two chips and each of $x\pm1$ gains one. A multiset $M$ is the
configuration $\sigma_M(x)=$ multiplicity of $x$ in $M$, and the averaging move on $x-1,x+1$ turns $\sigma$ into the
configuration that firing $x$ undoes. So if a legal firing sequence leads from $\tau$ to $\one_{[1,n]}$, reading it
backwards gives a sequence of averaging moves from $\{1,\dots,n\}$ to $\tau$, each with $|a-b|=2$; each step backwards
is legal because the site $x$ that fired was just given a chip at both $x-1$ and $x+1$. By Lemma~\ref{lem:phi} the
reversed sequence has exactly $(\Phi(\one_{[1,n]})-\Phi(\tau))/2$ moves.

Take $\tau=n\,\delta_{c}$ with $c=m+1$ when $n=2m+1$, and $\tau=m\,\delta_m+m\,\delta_{m+1}$ when $n=2m$. Both are
terminal for averaging, and $\Phi(\tau)$ is $0$, respectively $n/4$, which matches the proof of
Proposition~\ref{prop:upper}. So the following theorem gives the maximum. For odd $n$ it is the theorem of
\cite{ALSSTW} (also presented in \cite{Klivans}); we give one argument for both parities.

\begin{theorem}\label{thm:stab}
Every maximal legal firing sequence from $\tau$ ends at $\one_{[1,n]}$.
\end{theorem}

Write $\Delta v(x)=v(x-1)+v(x+1)-2v(x)$. If a firing sequence fires site $x$ exactly $u(x)$ times, it ends at
$\tau+\Delta u$; we call $u$ its \emph{odometer}.

\begin{lemma}[least action, \cite{FLP}]\label{lem:least}
Let $v:\mathbb Z\to\mathbb Z_{\ge0}$ be integer-valued with $\tau+\Delta v\le1$ everywhere. Then the odometer of every
legal firing sequence from $\tau$ satisfies $u\le v$.
\end{lemma}

\begin{proof}
If not, look at the first firing that takes some site $x$ to $v(x)+1$ firings. Just before it, $x$ has fired exactly
$v(x)$ times, as $v(x)$ is an integer, and every site $y$ has fired at most $v(y)$ times. So $x$ holds at most
$\tau(x)+v(x-1)+v(x+1)-2v(x)\le1$ chips and cannot fire.
\end{proof}

The integrality is needed: with a single pile of two chips and $v=\tfrac12$ at that site, the hypothesis holds but the
site fires once.

\begin{proof}[Proof of Theorem~\ref{thm:stab}]
Define $v$ as follows. For $n=2m+1$ let $d(x)=|x-c|$; for $n=2m$ let $d(x)=x-m$ when $x>m$ and $d(x)=m+1-x$ when
$x\le m$, so that $d=1$ at the two pile sites. Put
\[
v(x)=\binom{m-d(x)+1}{2}=\frac{(m-d(x))(m-d(x)+1)}{2}\quad\text{if } d(x)\le m,\qquad v(x)=0\text{ otherwise}.
\]
Then $v$ is a nonnegative integer function, and $\tau+\Delta v=\one_{[1,n]}$. Indeed, at a site of $[1,n]$ away from the pile, $d$ takes the values $j+1,j,j-1$ at $x-1,x,x+1$ (or the
reverse), and the second difference of $\binom{j+1}{2}$ in $j$ is $1$. This covers $x=1$ and $x=n$, where $d=m$ and
$v=0$, since the formula gives $0$ at $d=m+1$ as well. Outside $[1,n]$ the function $v$ and its neighbours vanish.
At the pile, $\Delta v(c)=2\binom m2-2\binom{m+1}2=-2m=1-n$ for odd $n$, and
$\Delta v=\binom{m-1}{2}-\binom m2=1-m$ at each of the two pile sites for even $n$. (Figure~\ref{fig:odometer} shows
$v$ for $n=7$.)

By Lemma~\ref{lem:least} every legal firing sequence from $\tau$ fires at most $\sum_x v(x)$ times, so maximal
sequences are finite. Let $u$ be the odometer of one, and $\sigma'=\tau+\Delta u$ its final configuration, which is
stable: $\sigma'\le1$. Lemma~\ref{lem:least} gives $w=v-u\ge0$, and $w$ has finite support. Also
$\Delta w=\one_{[1,n]}-\sigma'$.

For $x>n$ we have $\Delta w(x)=-\sigma'(x)\le0$, so the increments $w(x+1)-w(x)$ do not increase for $x\ge n$. They are
eventually $0$, hence all nonnegative there, so $w$ is nondecreasing on $[n,\infty)$; being eventually $0$ and
nonnegative, it is $0$ on $[n,\infty)$. Symmetrically $w=0$ on $(-\infty,1]$. On $[1,n]$ we have
$\Delta w=1-\sigma'\ge0$, so $w$ is convex there with $w(1)=w(n)=0$; hence $w\le0$ on $[1,n]$, and with $w\ge0$ this
gives $w=0$. So $u=v$ and $\sigma'=\tau+\Delta v=\one_{[1,n]}$.
\end{proof}

\begin{corollary}\label{cor:max}
$U(n)=\sum_x v(x)$, which is $(n^3-n)/24$ for odd $n$ and $(n^3-4n)/24$ for even $n$.
\end{corollary}

\begin{proof}
The reversal of a maximal firing sequence from $\tau$ is an averaging sequence from $\{1,\dots,n\}$ with $\sum v$ moves
that ends at $\tau$, a terminal state. For $n=2m+1$, $\sum v=\binom{m+1}2+2\sum_{j=1}^{m-1}\binom{j+1}2
=m(m+1)(2m+1)/6=(n^3-n)/24$. For $n=2m$, $\sum v=2\sum_{j=0}^{m-1}\binom{j+1}2=(m^3-m)/3=(n^3-4n)/24$. This meets
Proposition~\ref{prop:upper}.
\end{proof}

\section{The least number of moves}

\begin{proposition}\label{prop:lower}
Every terminating sequence from $\{1,\dots,n\}$ has at least $(n-1)/2$ moves for odd $n$, at least $(n-2)/2$ for
$n\equiv2\pmod 4$ and at least $n/2$ for $n\equiv0\pmod4$.
\end{proposition}

\begin{proof}
Let $D$ be the number of distinct values. A move removes one copy each of $a$ and $b$ and adds copies of
$(a+b)/2$, so $D$ falls by at most $2$. It starts at $n$ and ends at most $2$, so there are at least
$\lceil (n-2)/2\rceil$ moves, which is $(n-1)/2$ for odd $n$ and $(n-2)/2$ for even $n$.

Now let $n=4k$ and suppose a sequence has exactly $(n-2)/2$ moves. Then every move lowers $D$ by exactly $2$, and the
final state has exactly two values $p,q$. (It cannot be constant, as the mean $(n+1)/2$ is not an integer; so the
two values have opposite parity and $p+q$ is odd.) A move lowers $D$ by $2$ only if $a$ and $b$ both have
multiplicity $1$ and $(a+b)/2$ is already present. After such a move the midpoint has multiplicity at least $3$, so it
is never again removed as a singleton and is never removed at all; so it is $p$ or $q$. A value removed by a later move
is a singleton that was never a midpoint, hence an original element, and it cannot come back, because a midpoint must
already be present. So the $n-2$ removed values are distinct elements of $\{1,\dots,n\}$ other than $p,q$, they pair off
into the moves, and each pair has sum $2p$ or $2q$. Hence $\tfrac{n(n+1)}2-p-q$ is even. But $\tfrac{n(n+1)}{2}=2k(4k+1)$
is even and $p+q$ is odd, a contradiction.
\end{proof}

\begin{proposition}\label{prop:minconstr}
The bounds of Proposition~\ref{prop:lower} are attained.
\end{proposition}

\begin{proof}
For $n=2m+1$, average $a$ with $n+1-a$ for $a=1,\dots,m$; everything ends at $m+1$ (Hopkins \cite{MO}). For $n=4k+2$,
average $a$ with $4k+2-a$ for $a=1,\dots,2k$: the pairs use every value in $[1,4k+1]$ except $2k+1$, each pair is odd
or even as a whole, and the final state is $4k+1$ copies of $2k+1$ and one copy of $4k+2$, which have opposite parity.
For $n=4k$, for $i=0,\dots,k-1$ average $2k-2i$ with $2k+2+2i$ (giving two copies of $2k+1$), then $2k-1-2i$ with
$2k+1+2i$ (giving two copies of $2k$). The first move of round $i=0$ creates two more copies of $2k+1$, so the next
move may use one of them; every other value used is an untouched original. The final state has only the values $2k$ and
$2k+1$. This is $2k=n/2$ moves.
\end{proof}

Propositions~\ref{prop:upper} to~\ref{prop:minconstr} and Corollary~\ref{cor:max} prove Theorem~\ref{thm:main}.

\begin{remark}
Not every length between $L(n)$ and $U(n)$ occurs: YCor's list for $n=7$ is $3,5,6,8,11,14$, with $4$, $7$,
$9$, $10$, $12$ and $13$ missing. The set of attainable lengths is not described here.
\end{remark}

\section{The game}\label{sec:game}

In Stanley's game Alice and Bob alternate moves from $\{1,\dots,n\}$ and the last player to move wins. Ryba's symmetry
argument \cite{MO} gives Bob the win for every even $n$. For odd $n$ we have only data. Exhaustive search (Section
\ref{sec:verify}) gives a first-player win for every odd $n$ with $3\le n\le15$ ($n=1$ is terminal at the start), with
Sprague-Grundy values $1,3,1,3,8,4,10$ for $n=3,5,\dots,15$. The winning first moves show no clear pattern: for $n=13$
the only one is to average $2$ and $12$. A proof for all odd $n$ would need an idea we do not have.

\section{Verification}\label{sec:verify}

The whole of Theorem~\ref{thm:main} is formally verified in Lean~4 (folder \texttt{lean/}; sixteen planted false statements are each rejected). The release folder also holds three programs. An exhaustive search computes $L(n)$ and $U(n)$ by memoised search over all reachable multisets for
$n\le15$, and the game values for $n\le13$. A certificate program rebuilds both constructions for
every $n\le300$: it runs the chip-firing stabilisation from $\tau$, checks the odometer against $v$ and the final
configuration against $\one_{[1,n]}$, replays the reversed averaging moves checking each for legality, and replays the
minimal sequences; seven planted errors are each rejected. An independent recheck, written separately and sharing no
code, repeats the exhaustive search, game values included, to $n=16$, both constructions to $n=300$, and the algebra of the odometer
symbolically.

\paragraph{Acknowledgements and AI use.}
The problem is Stanley's \cite{MO}, after Patrek Ragnarsson; the small values are YCor's, the odd minimal sequence is
Sam Hopkins's and the even-$n$ game is Christopher Ryba's, all in \cite{MO}. The proofs, programs and text were
produced with AI assistance: Claude (Anthropic) found the arguments and wrote the programs and this note, and Codex
(OpenAI) checked the proof independently, wrote the independent recheck, and found the integrality condition needed in
Lemma~\ref{lem:least}. Theorem~\ref{thm:main}, with all four parts (Propositions~\ref{prop:upper}, \ref{prop:lower}, \ref{prop:minconstr} and Corollary~\ref{cor:max}, including Lemma~\ref{lem:least}), is formally verified in Lean~4 with Mathlib; for Theorem~\ref{thm:stab} the formalisation proves the existence of a legal firing sequence from $\tau$ to $\one_{[1,n]}$ with odometer $v$, which is all that Corollary~\ref{cor:max} uses, not the statement about every maximal sequence. The formalisation was written by Claude.

\end{document}